\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Polynomial decay of axial crossings for the random plane wave},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sinc}{sinc}

\title{Polynomial decay of axial crossings\\for the random plane wave}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For the random plane wave $F$, consider a cone of fixed opening angle
in $(0,\pi)$ truncated at axial distances $w$ and $qw$ from the apex.
For each of $\{F\ge0\}$, $\{F\le0\}$ and $\{F=0\}$, we prove that the
probability of a path in that set joining the two ends within the
truncated cone is at most $Cq^{-c}$. The bound holds for $w\ge1$ and
$q\ge2$, with positive constants depending only on the opening angle.
All boundary contacts are allowed. The proof combines a transverse barrier
obtained from a square crossing with an $L^2$ estimate for spatial
averages of crossing indicators and their products. After angular
truncation of the spectral representation, a bound in a single angular
variable gives a contraction uniform in the degree of the Gaussian chaos.
\end{abstract}

\section{Introduction}

Let $\sigma$ be probability arclength measure on $S^1$. The random plane
wave is the smooth, real, centered stationary Gaussian field $F$ on
$\R^2$ with covariance
\begin{equation}\label{eq:cov}
  \E[F(x)F(y)]=J_0(|x-y|)
  =\int_{S^1} e^{i(x-y)\cdot\omega}\,d\sigma(\omega).
\end{equation}
This normalization of Berry's random wave model \cite{Berry1977}
fixes the wave number at one. Write $Z=F^{-1}(0)$. We study paths in
$Z$ and in the two closed excursion sets at level zero.

For $0<\kappa<\infty$ define the closed trapezoid
\[
  D_\kappa(w,q)=\{(x,y)\in\R^2:w\le x\le qw,\ |y|\le\kappa x\}.
\]
Its ends are the segments at $x=w$ and $x=qw$. An \emph{axial crossing}
of $U(D_\kappa(w,q))$ in a set $E$ is a continuous path on $[0,1]$
in $E\cap U(D_\kappa(w,q))$ joining the images of the two ends under
the rigid motion $U$. The path may touch any part of the boundary,
including the corners. The ratio $q$ compares the distances from the
apex to the two ends measured along the axis.

\begin{theorem}\label{thm:main}
For every $0<\kappa<\infty$ there are constants
$0<c_\kappa,C_\kappa<\infty$ such that for all real $w\ge1$, $q\ge2$,
every deterministic Euclidean rigid motion $U$, and each of the sets
\[
  E=\{F\ge0\},\qquad E=\{F\le0\},\qquad E=Z,
\]
one has
\begin{equation}\label{eq:main}
  \Prob\bigl(E\cap U(D_\kappa(w,q))\text{ contains an axial crossing}\bigr)
  \le C_\kappa q^{-c_\kappa}.
\end{equation}
\end{theorem}

\subsection{Relation to planar Gaussian percolation}

A one-arm probability measures the chance that a connected set reaches
from a small scale to a large one. In the plane, circuits of the opposite
sign can obstruct such connections. Box-crossing estimates, as in the
work of Beffara and Gayet \cite{BG2017} on the Bargmann--Fock field,
provide a way to construct these circuits. Muirhead and Vanneuville
\cite[Theorem~1.11]{MV2020} proved polynomial one-arm decay under
hypotheses that include nonnegative covariance and quantitative decay.
The covariance in \eqref{eq:cov} changes sign, and the spectral measure
is supported on a circle. For background on these distinctions see
Beliaev \cite{Beliaev2022}.

For fields including the random plane wave, Muirhead, Rivera and
Vanneuville \cite[Corollary~4.11]{MRV2023} proved that almost surely
neither weak sign in a fixed half-plane has an unbounded component
meeting its boundary. To see the connection with our geometry, take
the half-plane $x\ge w$. For fixed $w$, only finitely many components
of either weak sign in this half-plane can meet the near end of
$D_\kappa(w,q)$. Indeed the restriction to this compact segment has
almost surely only simple zeros and hence finitely many zeros, as also
follows from Lemma~\ref{lem:score} below. The half-plane result therefore
gives convergence of the crossing probability to zero for fixed $w$.
Theorem~\ref{thm:main} gives a power bound that also applies when the
near end grows with $q$.

\subsection{Outline of the argument}

In a cone, a single transverse path can block every axial crossing.
We first obtain such an obstruction with probability bounded below
at each scale. A negative crossing of a square supplies the path.
Two nearby supporting directions of its image determine a placement
of a wider cone in which the path passes from one side to the other.
Only a bounded number of placements need be considered.

The difficulty is to accumulate these obstructions over many scales.
We allow the smaller crossing tests to move together by a random
translation before imposing the next test. A common change of origin
inside the field expectation then makes the displacement of each test
small compared with its own scale. Every crossing in the original cone
must pass all the displaced tests.

The gain at each step of the iteration in Section~\ref{sec:iteration}
comes from averaging over the translation.
For tests in a disk of radius $r$, keeping $O(r)$ angular modes of
the wave suffices up to an exponentially small error. On the $n$th
Gaussian chaos, a translation acts through the sum of $n$ unit
frequencies. This sum can be small even for large $n$. Once all but
one frequency are fixed, however, near cancellation confines the last
frequency to a short arc. The angular degree in that variable is
bounded independently of $n$. This gives the same variance reduction
at every positive degree and permits iteration for products of an
increasing number of tests.

\section{Averaging across scales}\label{sec:iteration}

We state the three estimates used in the proof, then give the iteration.
Section~\ref{sec:scores} treats the regularity of crossing events,
Section~\ref{sec:barrier} constructs the barrier, and
Section~\ref{sec:average} proves the averaging estimate.
Throughout, $B_r$ is the closed Euclidean disk of radius $r$ about
the origin, and $C$ denotes an absolute constant that may change
from line to line. Norms $\|\cdot\|_2$ of random variables are taken
with respect to the field probability law.

\subsection{Crossing tests and the three estimates}

Equip $\cC=C(\R^2,\R)$ with the topology of locally uniform convergence.
Let $P$ be a closed bounded convex quadrilateral with four genuine
corners and a designated pair of opposite sides. For $f\in\cC$ define
\begin{equation}\label{eq:score}
  S_P(f)=\sup_{\gamma}\min_{0\le t\le1}f(\gamma(t)),
  \qquad X_P(f)=\ind_{\{S_P(f)\ge0\}},
\end{equation}
where $\gamma$ ranges over continuous paths in $P$ joining the
designated sides. The score satisfies
\[
  |S_P(f)-S_P(g)|\le \|f-g\|_{\infty,P}
\]
by the same bound for the minimum along each path. A nonnegative
crossing implies $X_P(f)=1$, and $S_P(f)>0$ implies the existence
of a strictly positive crossing. We will not need attainment of the
supremum in \eqref{eq:score}.

For a face $B$ of $P$, including $P$ itself, write $\nabla_B$ for
the gradient along its affine span. At a vertex the condition
$\nabla_B f=0$ is vacuous. All faces are taken closed.

\begin{lemma}\label{lem:score}
For each fixed $P\subset B_r$ with $r\ge1$,
\begin{equation}\label{eq:small}
\begin{aligned}
 \Prob\bigl(|S_P(F)|\le e^{-6r}\bigr)
 &\le \Prob\bigl(\exists\, B,\ p\in B:
    |F(p)|\le e^{-6r},\ \nabla_B F(p)=0\bigr)\\
 &\le C e^{-r}.
\end{aligned}
\end{equation}
For each fixed $P$, the crossing events for the two weak signs and
for $Z$ are measurable on the completed probability space.
\end{lemma}

Fix $\kappa$ and introduce the constants
\begin{equation}\label{eq:shape}
  K=1+\kappa,\qquad J=\lceil100\pi K\rceil,\qquad
  b=(100KJ)^{-1}.
\end{equation}
The tests at scale $R$ will be axial crossings of
\[
  W_R=\{(x,y): bR\le x\le5R,\ |y|\le Kx\}.
\]
The extra width will accommodate the translations.

\begin{proposition}\label{prop:barrier}
Let $\Gamma=b\mathbb Z^2\cap[-3,3]^2$ and $\beta=(2J|\Gamma|)^{-1}$.
For every $R\ge1$,
\begin{equation}\label{eq:barrier}
  \Prob\bigl(X_{W_R}(F)=0\bigr)\ge\beta.
\end{equation}
\end{proposition}

For $z\in\R^2$ set $f_z(x)=f(x+z)$. Let $\rho_T$ denote uniform
probability measure on $[-T,T]^2$ and write
\[
  (A_TG)(f)=\int G(f_z)\,d\rho_T(z).
\]
The translation map $(f,z)\mapsto f_z$ is continuous on
$\cC\times\R^2$, so $A_T$ preserves bounded Borel functions.

\begin{proposition}\label{prop:average}
Let $r\ge1$ and let $k$ be a positive integer. Suppose that
\begin{equation}\label{eq:product}
 G(f)=\int \prod_{j=1}^{k(\lambda)} X_{P_{\lambda,j}}(f)\,d\nu(\lambda),
 \qquad 0\le k(\lambda)\le k,\qquad P_{\lambda,j}\subset B_r,
\end{equation}
where $\nu$ is a deterministic probability measure, the count is
measurable, and the tests are jointly measurable in $(\lambda,f)$.
An empty product equals one. If $T\ge1120r$, then
\begin{equation}\label{eq:average}
 \|(A_TG)(F)-\E G(F)\|_2^2
 \le \tfrac12\Var(G(F))+Ck e^{-r}.
\end{equation}
\end{proposition}

\subsection{Proof of Theorem~\ref{thm:main}}

\begin{proof}
We first consider the nonnegative crossing in the original coordinates.
Choose
\[
 a=\frac{b}{4K},\qquad D=6(1+K),\qquad L=\frac{1200D}{a},
\]
and, for $i\ge0$, set
\begin{equation}\label{eq:scales}
 R_i=\frac{2w}{b}L^i,\qquad T_i=aR_i,\qquad r_i=DR_i.
\end{equation}
The choice in \eqref{eq:scales} gives $T_{i+1}=1200r_i$.
Put $X_i=X_{W_{R_i}}$ and define recursively
\begin{equation}\label{eq:rec}
 g_0=X_0,\qquad g_i=X_i\, A_{T_i}g_{i-1}\quad(i\ge1).
\end{equation}
These Borel functions take values in $[0,1]$.

\smallskip
\noindent\emph{Recentering the tests.}
Take independent auxiliary vectors $d_i$ with laws $\rho_{T_i}$,
also independent of $F$, and write $\E_d$ for integration over them.
Expanding \eqref{eq:rec} gives
\begin{equation}\label{eq:expand}
 g_m(f)=\E_d\prod_{j=0}^m X_j(f_{s_j}),
 \qquad s_j=\sum_{\ell=j+1}^{m}d_\ell .
\end{equation}
Indeed, each new average translates all earlier tests by the same
vector and leaves the new test at the origin. Empty sums are zero.

The shifts in \eqref{eq:expand} can be large on the scale of the
earliest tests. For each fixed tuple of vectors, stationarity allows
us to subtract $s_0$ from every shift inside the field expectation.
Fubini's theorem gives
\begin{equation}\label{eq:recenter}
 \E g_m(F)=\E_d\E_F\prod_{j=0}^m X_j(F_{z_j}),
 \qquad z_j=s_j-s_0=-\sum_{\ell=1}^{j}d_\ell .
\end{equation}
Now $\|z_j\|_\infty\le 2aR_j$ by geometric summation, since $L\ge2$.

Assume $6R_m\le qw$. The test $X_j(f_{z_j})$ uses the translated
polygon $z_j+W_{R_j}$. Its axial interval
\[
 I_j=z_{j,1}+[bR_j,5R_j]
\]
lies in $[w,qw]$ because $b-2a\ge b/2$, $bR_0/2=w$, and $5+2a\le6$.
If $(x,y)\in D_\kappa(w,q)$ and $x\in I_j$, set
$(x',y')=(x,y)-z_j$. Then $x'\ge bR_j$ and
\[
 |y'|\le \kappa x'+2aKR_j
       =\kappa x'+bR_j/2\le Kx'.
\]
Thus the part of the original trapezoid over $I_j$ lies in the
translated polygon. Orient an axial crossing from left to right.
Stop at its first hit of the right endpoint of $I_j$ in the axial
coordinate, and start at its last hit of the left endpoint before
that time. By continuity the intervening subpath stays over $I_j$.
A nonnegative crossing therefore forces every factor in
\eqref{eq:recenter} to equal one for every allowed tuple of shifts.
Writing $\mathcal D$ for this crossing event, we have
\begin{equation}\label{eq:compare}
  \Prob(\mathcal D)\le \E g_m(F)\le \|g_m(F)\|_2.
\end{equation}

\smallskip
\noindent\emph{Decay of the second moment.}
For localization we return to \eqref{eq:expand} with $m=i$.
Each shift there has sup norm at most $2aR_i$. All the polygons
in that formula lie in $B_{r_i}$, since
\[
  5\sqrt{1+K^2}+2\sqrt{2}\,a\le D.
\]
Thus $g_i$ satisfies \eqref{eq:product} with $k=i+1$ and $r=r_i$.
Joint measurability follows from continuity of translation and of
each score before thresholding.

Set $v_i=\E[g_i(F)^2]$ and $\mu_i=\E g_i(F)$. The identity
$g_i=X_i g_i$, Cauchy--Schwarz, and Proposition~\ref{prop:barrier}
give
\begin{equation}\label{eq:mean}
  \mu_i^2\le\Prob(X_i(F)=1)v_i\le(1-\beta)v_i.
\end{equation}
Averaging preserves the mean by stationarity. Dropping $X_{i+1}$
from the squared product in \eqref{eq:rec} and applying
Proposition~\ref{prop:average}, we obtain
\begin{align*}
 v_{i+1}
 &\le\|(A_{T_{i+1}}g_i)(F)\|_2^2\\
 &\le \mu_i^2+\tfrac12(v_i-\mu_i^2)+C(i+1)e^{-r_i}\\
 &\le \theta v_i+C(i+1)e^{-r_i},
 \qquad \theta=1-\beta/2\in(0,1),
\end{align*}
where the last line uses \eqref{eq:mean}. Since $r_i\ge2^i$ and
$v_0\le1$, iteration gives
\[
 v_m\le C_*\theta^m,\qquad
 C_*=1+C\sum_{i\ge0}(i+1)\theta^{-i-1}e^{-2^i}<\infty .
\]
The series converges by the ratio test, and $C_*$ is independent of $w$.

For $q\ge q_0=12/b$, take $m=\lfloor\log(q/q_0)/\log L\rfloor$.
Then $6R_m\le qw$, and \eqref{eq:compare} yields
\[
 \Prob(\mathcal D)\le\sqrt{C_*/\theta}\,(q/q_0)^{-c_\kappa},
 \qquad c_\kappa=\frac{-\log\theta}{2\log L}>0.
\]
Taking $C_\kappa=\sqrt{C_*/\theta}\,q_0^{c_\kappa}$ also covers
$2\le q<q_0$ by the trivial probability bound. Negating $F$ gives
the nonpositive case, and each nodal crossing is a nonnegative
crossing. Finally, the centered Gaussian law with covariance
\eqref{eq:cov} is invariant under every deterministic rigid motion,
including reflections. This proves \eqref{eq:main}.
\end{proof}

\section{Crossing scores and exact paths}\label{sec:scores}

\subsection{Critical values on faces}

Call an attained level $s$ of a smooth function $f$ on a neighborhood
of $P$ regular on the faces if for every face $B$ and every $p\in B$
with $f(p)=s$ one has $\nabla_B f(p)\ne0$. In particular the level
avoids the vertices.

\begin{lemma}\label{lem:flow}
At a level $s$ regular on the faces there is a smooth compactly
supported vector field $V$ on $\R^2$ whose flow preserves $P$ and
each edge in both time directions. For some $c,\eta>0$ it satisfies
\begin{equation}\label{eq:flow}
 Df\,V\ge0\quad\text{on }P,\qquad
 Df\,V\ge c\quad\text{on }P\cap\{|f-s|\le\eta\}.
\end{equation}
Consequently $S_P(f)$ is a critical value of the restriction of $f$
to some face of $P$.
\end{lemma}

\begin{proof}
At each point $p$ of the level in $P$, choose a vector $v_p$ parallel
to the smallest face containing $p$ and satisfying $Df(p)v_p>0$.
The inequality persists on a ball about $p$ which we take small
enough to miss all vertices and all edges that do not contain $p$.
Multiply the vector by a smooth nonnegative bump supported in the
ball and positive near $p$. Sum finitely many of these vector fields
whose positive bump regions cover $P\cap\{f=s\}$. The sum $V$ is
tangent to every edge and vanishes at the vertices. Compactness
gives \eqref{eq:flow}. Its global flow $\Phi_t$ preserves each edge
by uniqueness for the restricted and ambient differential equations
and by fixation of the endpoints. An interior trajectory cannot hit
the boundary, by the same uniqueness in reverse time.

The score $s=S_P(f)$ lies between the minimum and maximum of $f$ on
$P$, so connectedness makes it an attained value of $f$. If it were
regular on the faces, choose a crossing path with minimum greater than
$s-\eta/2$. Apply $\Phi_{\eta/c}$ to the path. By \eqref{eq:flow},
each point reaches at least $s+\eta/2$ by that time and can never
fall below this threshold thereafter. The endpoints stay on the
designated sides. This contradicts the definition of $s$.
\end{proof}

\subsection{A uniform small interval estimate}

\begin{proof}[Proof of Lemma~\ref{lem:score}, probability estimate]
Lemma~\ref{lem:flow} gives the first inequality of \eqref{eq:small}.
The event in the middle is measurable. Indeed for $h=e^{-6r}$ it
amounts to the vanishing, on at least one face $B$, of the minimum of
\[
  p\longmapsto (|F(p)|-h)_++|\nabla_B F(p)|.
\]
One may take the infimum over a fixed countable dense subset of the
face and evaluate derivatives by difference quotients on the event
of smooth sample paths.

For a face of dimension $d$, choose an orthonormal basis of directions
parallel to it. The $d+1$ coordinates of $(F(p),\nabla_B F(p))$ are
independent Gaussians of variances $1,1/2,\ldots,1/2$, respectively.
This follows by differentiating \eqref{eq:cov} and using the first two
moments $0$ and $I_2/2$ of $\sigma$. In particular the joint density
is bounded uniformly in the face and its orientation. Each coordinate
derivative of $F$ through order four has variance at most one.
To justify these assertions, the spectral factors for the difference
quotients converge in $L^2(\sigma)$ to products of the factors
$i\omega_j$ times $e^{ip\cdot\omega}$ by compactness of the spectral
support. The quotients are therefore Cauchy in mean square and the
jointly Gaussian limits agree with the smooth sample derivatives.

For any first or second coordinate derivative $Y$ and any unit
coordinate square $Q$,
\[
 \sup_Q |Y|\le\int_Q \bigl(|Y|+|Y_x|+|Y_y|+|Y_{xy}|\bigr).
\]
Indeed the unit interval inequality $\sup |u|\le\int(|u|+|u'|)$
follows by integrating the fundamental theorem of calculus over the
starting point. Applying it in both variables gives the display.
By Cauchy--Schwarz the right-hand side has second moment at most $16$.
Cover $B_r$ by at most $C(1+r)^2$ such squares and put $M=e^r$.
Bounding each first and second derivative by $M/2$ suffices to
bound both the gradient norm and the Hessian operator norm by $M$.
Thus Markov's inequality gives
\begin{equation}\label{eq:except}
 \Prob\left(\sup_{B_r}\max\{|\nabla F|,\|D^2F\|_{\rm op}\}>M\right)
 \le C(1+r)^2M^{-2}.
\end{equation}

On each $d$-dimensional face take a maximal $h/M$-separated set.
It is an $h/M$-net, with at most $C(1+rM/h)^d$ points by packing
disjoint balls of half that radius in the affine span. Use the vertex
itself for $d=0$. Outside the event in \eqref{eq:except}, a point
as in \eqref{eq:small} forces, at a nearest net point, $|F|\le2h$
and each tangential derivative to have absolute value at most $h$.
These bounds follow by integration along the segment joining the
two points. The joint density bound gives probability at most
$Ch^{d+1}$ for these inequalities at any specified net point.
Summing over the faces gives the bound
\[
 C(1+r)^2e^{-2r}
 + C\sum_{d=0}^2(1+r e^{7r})^d e^{-6r(d+1)}
 \le C e^{-r}.
\]
In particular no lower bound on an edge length or a corner angle is
needed for the constant in \eqref{eq:small}.
\end{proof}

\subsection{Measurability of the nodal crossing}

\begin{proof}[Proof of Lemma~\ref{lem:score}, exact events]
With $P$ fixed, let $r$ tend to infinity in \eqref{eq:small}.
Almost surely there is no critical zero on any face and the score is
nonzero. This also holds for $-F$. Thus the weak sign crossings agree
almost surely with $\{S_P(F)>0\}$ and $\{S_P(-F)>0\}$, respectively.

For a nodal crossing the necessary score condition is
$S_P(-|F|)=0$. We prove its sufficiency on the event of no critical
zero. If $F$ has no zero on $P$, compactness makes this score strictly
negative. Otherwise apply Lemma~\ref{lem:flow} at level zero. For each
$p\in P$ with $|F(p)|<\eta/2$ there is a unique signed time $\tau(p)$
such that
\[
 F(\Phi_{\tau(p)}(p))=0,\qquad |\tau(p)|\le |F(p)|/c .
\]
For a negative value follow the flow forward, and for a positive value
follow it backward. The derivative bound holds up to the hit, and
monotonicity with strict increase near zero gives uniqueness. The time
depends continuously on $p$. Along any convergent sequence in the band
with limit there, the times are bounded and every subsequential limit
solves the limiting hit equation.

The map $p\mapsto\Phi_{\tau(p)}(p)$ thus retracts the band onto
$P\cap Z$ and keeps points of each edge on that edge. A score of zero
for $-|F|$ supplies a crossing path wholly in the band. Composing with
the retraction produces the desired nodal path. All three events
therefore agree off a measurable null set with Borel score events,
which proves the assertion on the completion.
\end{proof}

\section{A transverse barrier from a square crossing}\label{sec:barrier}

We prove Proposition~\ref{prop:barrier} in two steps. The first uses
the symmetries of a square to obtain a strictly negative path. The
second is deterministic and places a copy of $W_R$ so that every
axial crossing meets this path.

\subsection{The square}

Let $Q=[-R,R]^2$ and let $S_{\rm LR}$ and $S_{\rm TB}$ denote its
scores for the left and right sides and the top and bottom sides,
respectively.

\begin{lemma}\label{lem:square}
Every continuous $f$ on $Q$ satisfies
\begin{equation}\label{eq:dual}
 \max\{S_{\rm LR}(-f),S_{\rm TB}(f)\}\ge0 .
\end{equation}
Consequently, with probability at least $1/2$ there is a left-to-right
path in $Q$ whose image $A$ satisfies $\max_A F<0$.
\end{lemma}

\begin{proof}
Triangulate a square grid by a diagonal in each cell. Label a vertex
minus if $f\le0$ there and plus otherwise. Attach a fan of triangles
to each side by joining an exterior vertex to every grid vertex of
that side. For each adjacent pair of exterior vertices add the triangle
they form with the common grid corner. This gives a triangulated disk
whose boundary consists of the four exterior edges. Label the left
and right exterior vertices minus and the top and bottom ones plus.

Mark all minus vertices reachable from the left exterior vertex by
a walk of minus vertices, including the starting vertex. If the right
exterior vertex is marked, remove the endpoints of a simple such path
to obtain a minus grid crossing. Otherwise the only marked exterior
vertex is the left one. In each triangle of mixed marking join the
midpoints of the two edges across which the marking changes. Each
interior midpoint used in this construction has degree two. The only
degree-one midpoints are on the two exterior edges incident to the
left vertex. A chain therefore joins them.

The unmarked endpoint of every edge crossed by the chain is plus,
since every minus neighbor of a marked vertex is marked. Consecutive
unmarked endpoints coincide or are adjacent in a triangle, giving
a plus walk from the exterior top to the exterior bottom. Take the
portion from the last visit to the exterior top before the first
visit to the exterior bottom up to that bottom visit. Its interior
vertices form a plus grid crossing, since the other two exterior
vertices are minus and there is no top-to-bottom exterior edge.

Along the linearly interpolated grid crossing, the appropriate function
$-f$ or $f$ is bounded below by minus its modulus of continuity at the
mesh diameter. Letting the mesh tend to zero gives \eqref{eq:dual}.
By quarter-turn invariance and sign symmetry, the two events that the
scores in \eqref{eq:dual} are nonnegative have the same probability,
hence each has probability at least $1/2$. Lemma~\ref{lem:score}
excludes a zero first score almost surely. A strictly positive score
for $-F$ provides the required path.
\end{proof}

\subsection{Supporting directions and a finite set of placements}

For $0\le j\le J$ let
\[
 u_j=(\cos(j\pi/J),\sin(j\pi/J)),\qquad
 v_j=(-\sin(j\pi/J),\cos(j\pi/J)).
\]
Consider the $J|\Gamma|$ rigid motions
\begin{equation}\label{eq:placements}
 U_{j,g}(x,y)=Rg+xu_j+yv_j,\qquad 0\le j<J,\quad g\in\Gamma .
\end{equation}

\begin{lemma}\label{lem:place}
Let $A$ be the image of any left-to-right path in $Q$. For at least
one placement \eqref{eq:placements}, the path in the coordinates
$U_{j,g}^{-1}$ stays in $bR<x<5R$ and visits both $y>Kx$ and $y<-Kx$.
\end{lemma}

\begin{proof}
For each $j$ choose $p_j\in A$ minimizing $u_j\cdot p$ over $p\in A$.
The horizontal coordinates of $p_0$ and $p_J$ are $-R$ and $R$.
By the triangle inequality some consecutive pair $p=p_j$,
$p'=p_{j+1}$ satisfies $d=|p'-p|\ge2R/J$. Put $u=u_j$, $v=v_j$.
The two minimizing properties give
\begin{equation}\label{eq:support}
\begin{aligned}
 0\le H:=u\cdot(p'-p)
 &\le (u-u_{j+1})\cdot(p'-p)\\
 &\le \pi d/J\le d/(100K).
\end{aligned}
\end{equation}
Also $bR\le d/(200K)$ by \eqref{eq:shape}. Thus the two support
points are separated mainly in the $v$ direction, and all of $A$
lies in the half-plane $u\cdot(a-p)\ge0$.

Choose an initial origin
\[
 o_*=\frac{p+p'}2-\left(\frac H2+\frac{d}{10K}\right)u .
\]
Since $d\le2\sqrt2 R<3R$,
\[
 |o_*|\le\bigl(\sqrt2+3(1/200+1/10)\bigr)R<2R.
\]
Round both original coordinates to the nearest multiples of $bR$.
The resulting $o$ belongs to $R\Gamma$ and satisfies $|o-o_*|\le bR$.
In the coordinates $x=u\cdot(a-o)$, $y=v\cdot(a-o)$, each $a\in A$
satisfies
\[
 x\ge d/(10K)-bR\ge19bR,\qquad
 x\le(\sqrt2+2+b)R<5R .
\]
Here the lower bound follows from the supporting line at $p$.

Before rounding, the axial coordinates of $p,p'$ are $d/(10K)$
and $d/(10K)+H$. After rounding both satisfy
\[
 Kx\le(1/10+1/100+1/200)d<d/8.
\]
Their transverse coordinates before rounding are opposite, of
magnitude $\sqrt{d^2-H^2}/2\ge99d/200$ by \eqref{eq:support}.
Each changes by at most $d/200$, so the signs remain opposite and
both magnitudes exceed $d/3$. Taking $g=o/R$ proves the claim.
\end{proof}

\subsection{Intersection with every axial path}

\begin{proof}[Proof of Proposition~\ref{prop:barrier}]
Use the placement in Lemma~\ref{lem:place} for a path as in
Lemma~\ref{lem:square}. In its new coordinates take the piece between
visits to the two indicated regions, orienting it from above $y=Kx$
to below $y=-Kx$. Apply the injective transformation
\[
 (x,y)\longmapsto (x,y/(Kx))\qquad(x>0).
\]
Call the transformed piece $c(t)$ and an arbitrary transformed axial
path of $W_R$ from left to right $a(s)$, with both parameters in
$[0,1]$. The continuous function $G(s,t)=a(s)-c(t)$ satisfies
\begin{equation}\label{eq:facesigns}
 G_1(0,t)<0<G_1(1,t),\qquad G_2(s,0)<0<G_2(s,1).
\end{equation}
These inequalities are strict even when the axial path visits corners.

For completeness, triangulate a fine square grid in the parameter
square. Label each vertex $1$ if $G_1<0$, otherwise $2$ if $G_2<0$,
and $3$ in all remaining cases. By \eqref{eq:facesigns} the bottom
has only labels $1$ and $2$, starting at $1$ and ending at $2$.
Hence an odd number of bottom edges carry the pair $\{1,2\}$.
No other boundary edge carries it, since the left has only $1$,
the right has no $1$, and the top has no $2$. Counting incidences
of such edges with triangles counts each interior edge twice.
Only a triangle with all three labels contributes an odd number,
so one exists. As the mesh tends to zero, pass to a subsequence
along which its three vertices converge to a common point.
There label $1$ gives $G_1\le0$, label $2$ gives $G_1\ge0$ and
$G_2\le0$, and label $3$ gives $G_1,G_2\ge0$. This is a zero of $G$.

Thus every axial path of $U_{j,g}(W_R)$ meets $A$. Its minimum of
$F$ is bounded above by the same strictly negative number $\max_A F$.
Taking the supremum over paths preserves this strict bound.
Consequently
\[
 \{S_{\rm LR}(-F)>0\}
 \subseteq
 \bigcup_{j=0}^{J-1}\ \bigcup_{g\in\Gamma}
       \{S_{U_{j,g}(W_R)}(F)<0\}.
\]
This deterministic inclusion avoids any measurable choice of a
crossing or of support points. By rigid motion invariance each event
in the union has probability $\Prob(X_{W_R}(F)=0)$. Lemma~\ref{lem:square}
and the union bound give \eqref{eq:barrier}.
\end{proof}

\section{Contraction under spatial averaging}\label{sec:average}

This section proves Proposition~\ref{prop:average}. We first approximate
all tests in $B_r$ using one finite set of Gaussian coordinates.
We then analyze spatial averaging on functions of these coordinates.
The projection used for the approximation is centered at the origin.
When the field is translated, we translate the coordinates as well.

\subsection{Angular truncation}

Consider the real Hilbert space
\[
 \cH=\{h\in L^2(S^1,\sigma;\mathbb C):
       h(-\omega)=\overline{h(\omega)}\text{ a.e.}\}
\]
with inner product $\langle h,g\rangle=\int h\overline g\,d\sigma$.
Antipodal symmetry makes this inner product real. In the angular
coordinate $\alpha$, a real orthonormal basis $\mathcal E$ consists of
\begin{equation}\label{eq:basis}
 1,\qquad \sqrt2\,i^j\cos(j\alpha),\quad
 \sqrt2\,i^j\sin(j\alpha)\qquad(j\ge1).
\end{equation}
Indeed, the real part of an element of $\cH$ has only even harmonics
and its imaginary part only odd harmonics, so Fourier completeness
applies. For independent standard real Gaussians $\xi_e$, $e\in\mathcal E$,
define
\[
 W(h)=\sum_{e\in\mathcal E}\langle h,e\rangle\xi_e
\]
in mean square. This real linear Gaussian family has covariance
$\E[W(h)W(g)]=\langle h,g\rangle$. Write $h_x(\omega)=e^{ix\cdot\omega}$.
Then $W(h_x)$ has covariance \eqref{eq:cov}.

Let $N=\lceil12r\rceil$ and let $\mathcal E_N$ be the basis elements
through order $N$. Put $V_N=\operatorname{span}_{\R}\mathcal E_N$,
$D_N=\dim V_N=2N+1$, and denote the orthogonal projection onto $V_N$
by $\Pi_N$. Define
\[
 F_N(x)=W(\Pi_N h_x),\qquad \xi=(W(e))_{e\in\mathcal E_N}.
\]

\begin{lemma}\label{lem:approx}
In the spectral realization of $F$, for $G$ as in \eqref{eq:product}
and $H=\E[G(F)\mid\xi]$ one has
\begin{equation}\label{eq:projection}
 \varepsilon^2:=\|G(F)-H\|_2^2\le Ck e^{-r},\qquad
 \E H=\E G(F),\qquad \Var(H)\le\Var(G(F)).
\end{equation}
\end{lemma}

\begin{proof}
Every coefficient of order $j\ge1$ of $h_x$ in \eqref{eq:basis}
is at most $r^j/j!$ in absolute value for $x\in B_r$. Indeed, the
Taylor polynomial of $e^{ix\cdot\omega}$ through order $j-1$ in
$x\cdot\omega$ belongs to $\cH$ and has angular degree below $j$.
The integral remainder on the real axis has supremum at most $r^j/j!$,
which also bounds its inner product with a unit vector. For $j>N$,
\[
 r^j/j!\le (er/j)^j\le 4^{-j}.
\]
The factorial bound follows by comparison of $\sum_{\ell=1}^j\log\ell$
with the integral of $\log t$ from $1$ to $j$.

On every integer disk the expected sum of the uniform norms of the
terms in the series for $W(h_x)$ is finite. Thus the series converges
locally uniformly almost surely. Its continuous sum agrees with
$W(h_x)$ at each fixed $x$ and has the law of $F$ on $\cC$, since
evaluations on a countable dense set determine that law. Use this
sum for $F$. There are two basis elements per positive order and
$\E|\xi_e|\le1$, so
\begin{equation}\label{eq:tail}
 \E\|F-F_N\|_{\infty,B_r}
 \le2\sum_{j>N}4^{-j}
 =\tfrac23\,4^{-N}\le e^{-13r}.
\end{equation}
Here $e^{13}<3^{13}<4^{12}$. The probability of a uniform error
greater than $e^{-6r}$ is at most $e^{-7r}$ by Markov's inequality.

For each fixed $\lambda$, disagreement of the products for $F$ and
$F_N$ in \eqref{eq:product} requires either this exceptional error or
at least one score of $F$ within $e^{-6r}$ of zero, by the Lipschitz
property of the scores. Lemma~\ref{lem:score} and the union bound give
probability at most $Ck e^{-r}$. The squared difference of the two
products is the indicator of disagreement. Jensen's inequality and
Fubini's theorem therefore yield
\[
  \|G(F)-G(F_N)\|_2^2\le Ck e^{-r}.
\]
Only the estimate for each fixed $\lambda$ was used. Since $G(F_N)$
is a function of $\xi$, the $L^2$ projection property of conditional
expectation gives the first assertion of \eqref{eq:projection}.
The other two follow from preservation of the mean and orthogonal
projection of the centered variable.
\end{proof}

\subsection{Translating the coordinates}

Multiplication by the phase
\[
 (M_z h)(\omega)=e^{iz\cdot\omega}h(\omega)
\]
is an orthogonal operator on $\cH$, with inverse $M_{-z}$, and
$M_z h_x=h_{x+z}$. Define $\xi(z)=(W(M_z e))_{e\in\mathcal E_N}$.
For a real square-integrable function $Y=\psi(\xi)$ take a Borel
representative $\psi$ and set
\[
 Y_z=\psi(\xi(z)),\qquad \cA_TY=\int Y_z\,d\rho_T(z).
\]

These coordinates have jointly measurable versions. For $|z|\le R$
and $e\in\mathcal E_N$, any coefficient of order $j>N$ of $M_z e$
is bounded in absolute value by $R^{j-N}/(j-N)!$. To see this,
multiply the Taylor polynomial of the phase through order $j-N-1$
by $e$. The result has angular degree below $j$, and the $L^2(\sigma)$
norm of the remainder is bounded by the uniform error of the phase
times $\|e\|_{\cH}=1$. As in \eqref{eq:tail}, this gives almost sure
locally uniform convergence of the coordinate series in $z$.

For every fixed $z$ the joint law of $(F_z,\xi(z))$ is that of
$(F,\xi)$, by covariance preservation on finite evaluations and
continuity of the fields. Thus Fubini's theorem and Jensen's
inequality make $\cA_TY$ well defined in $L^2$, independently of the
representative, with $\|\cA_TY\|_2\le\|Y\|_2$. Taking a Borel
representative for $H$ in Lemma~\ref{lem:approx}, we obtain
\begin{equation}\label{eq:joint}
 \|G(F_z)-H_z\|_2=\varepsilon\qquad(z\in\R^2).
\end{equation}
The joint law is essential here, since $M_z$ need not preserve $V_N$.

\subsection{Gaussian polynomials and the translation multiplier}

For $h\in\cH$ and $n\ge0$ define
\[
 Q_n(h)=\left.\frac{d^n}{dt^n}
 \exp\bigl(tW(h)-t^2\|h\|_{\cH}^2/2\bigr)\right|_{t=0}.
\]
The expectation of the product of two generating exponentials with
parameters $s,t$ and vectors $h,g$ is $\exp(st\langle h,g\rangle)$.
Differentiating under the expectation, justified by Gaussian
exponential integrability, gives
\begin{equation}\label{eq:chaos}
 \E[Q_n(h)Q_m(g)]=\ind_{\{n=m\}}\,n!\langle h,g\rangle^n .
\end{equation}
For $h\in V_N$, $Q_n(h)$ has leading term $W(h)^n$. These polynomials
span the polynomials in $\xi$ as $n$ and $h$ vary. Indeed, polarization
gives
\[
 \prod_{j=1}^n x_j=
 \frac{1}{2^n n!}\sum_{\epsilon\in\{-1,1\}^n}
 \left(\prod_{j=1}^n\epsilon_j\right)
 \left(\sum_{j=1}^n\epsilon_j x_j\right)^n .
\]
Applying the identity to Gaussian coordinates, allowing repetitions,
proves the assertion by induction on the degree, starting with
$Q_0=1$. The span at fixed $n$ is the homogeneous Gaussian chaos of
order $n$ for these coordinates. Translation replaces $Q_n(h)$ by
$Q_n(M_z h)$, so different orders remain orthogonal even at different
shifts.

We recall a density argument to pass from polynomials to arbitrary
functions of $\xi$. Let $\gamma$ be standard Gaussian measure on
$\R^{D_N}$ and suppose $b_0\in L^2(\gamma)$ is orthogonal to all
polynomials. For real $u\in\R^{D_N}$ the function
\[
 t\longmapsto\int b_0(x)e^{t u\cdot x}\,d\gamma(x)
\]
is entire by Cauchy--Schwarz and Gaussian exponential moments on
bounded parameter sets. All its derivatives at zero vanish. Taking
$t=i$ shows that the finite measure $b_0\gamma$ has zero Fourier
transform. Its convolution with the centered Gaussian density of
covariance $\delta^2 I$ vanishes for every $\delta>0$, by inserting
the Fourier integral of the density and applying Fubini with the
integrable factor $e^{-\delta^2|u|^2/2}$. As $\delta\downarrow0$
these convolutions converge against continuous compactly supported
tests to $b_0\gamma$ by dominated convergence. Thus $b_0=0$ almost
everywhere, proving density.

Fix $n\ge1$ and a real finite linear combination
$Y=\sum_\ell c_\ell Q_n(h_\ell)$ with $h_\ell\in V_N$. Set
\[
 P(\omega_1,\ldots,\omega_n)
   =\sum_\ell c_\ell\prod_{j=1}^n h_\ell(\omega_j),
 \qquad \Omega=\sum_{j=1}^n\omega_j.
\]
Expanding the powers of inner products in \eqref{eq:chaos} as product
integrals yields
\[
 \E[Y_z Y_{z'}]
 =n!\int_{(S^1)^n}e^{i(z-z')\cdot\Omega}|P|^2\,d\sigma^{\otimes n}.
\]
In particular $\|Y\|_2^2=n!\int |P|^2\,d\sigma^{\otimes n}$. Integrate
in both shifts against $\rho_T$ and use Fubini's theorem to obtain
\begin{equation}\label{eq:mult}
 \|\cA_T Y\|_2^2
 = n!\int_{(S^1)^n}|m_T(\Omega)|^2|P|^2\,d\sigma^{\otimes n},
\end{equation}
where direct integration over the two intervals gives
\[
 m_T(\zeta)=\int e^{iz\cdot\zeta}\,d\rho_T(z)
 =\sinc(T\zeta_1)\sinc(T\zeta_2).
\]
Here $\sinc(t)=\sin(t)/t$ for $t\ne0$ and $\sinc(0)=1$.

\subsection{A bound in one angular variable}

\begin{lemma}\label{lem:angle}
Let $T\ge1120r$ and $N=\lceil12r\rceil$ with $r\ge1$. For every
$u\in\R^2$ and every trigonometric polynomial $p$ on $S^1$ of
degree at most $N$,
\begin{equation}\label{eq:arc}
 \int_{S^1}|m_T(\omega+u)p(\omega)|^2\,d\sigma(\omega)
 \le \frac{31}{140}\int_{S^1}|p(\omega)|^2\,d\sigma(\omega).
\end{equation}
\end{lemma}

\begin{proof}
Cauchy--Schwarz on the Fourier coefficients and orthonormality give
\[
  \sup_{S^1}|p|^2\le D_N\int_{S^1}|p|^2\,d\sigma .
\]
Put $\delta=4/T<1$ and $I=\{\omega\in S^1:|\omega+u|\le\delta\}$.
If $I$ is nonempty, it lies within chord distance $2\delta$ of any
one of its points. Consequently
\[
 \sigma(I)\le\frac{2\arcsin\delta}{\pi}\le\delta,
\]
where the second inequality follows from convexity of $\arcsin$ on
$[0,1]$. On $I$ use $|m_T|\le1$. Off $I$ one coordinate of $\omega+u$
has magnitude at least $\delta/\sqrt2$, so
\[
 |m_T(\omega+u)|^2\le \frac{2}{(T\delta)^2}=\frac18 .
\]
The two contributions give the coefficient
\[
 \frac{4D_N}{T}+\frac18
 \le\frac{108}{1120}+\frac18=\frac{31}{140},
\]
since $D_N\le24r+3\le27r$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:average}]
In \eqref{eq:mult} fix $\omega_2,\ldots,\omega_n$ and set
$u=\sum_{j=2}^n\omega_j$, with $u=0$ for $n=1$. The function
$\omega_1\mapsto P(\omega_1,\ldots,\omega_n)$ has degree at most $N$
in the first angle, regardless of $n$. Apply \eqref{eq:arc}
from Lemma~\ref{lem:angle}
and integrate over the remaining variables. Since $31/140<1/4$,
\[
 \|\cA_TY\|_2^2\le\tfrac14\|Y\|_2^2
\]
on every positive chaos. Orthogonality at all pairs of shifts in
\eqref{eq:chaos} allows these squared estimates to be summed over
orders for any centered polynomial. Subtracting the means from
polynomial approximations and using the $L^2$ continuity of $\cA_T$
extends the estimate to all centered square-integrable functions
of $\xi$.

Finally apply Jensen's inequality to \eqref{eq:joint} and use
\eqref{eq:projection} to get
\begin{align*}
 \|(A_TG)(F)-\E G(F)\|_2
 &\le \|(A_TG)(F)-\cA_T H\|_2
       +\|\cA_T(H-\E H)\|_2\\
 &\le \varepsilon+\tfrac12\sqrt{\Var(G(F))}.
\end{align*}
Squaring bounds the result by $2\varepsilon^2+\Var(G(F))/2$.
The bound for $\varepsilon^2$ in \eqref{eq:projection} proves
\eqref{eq:average}.
\end{proof}

\section{Discussion}

The role of the cone is particularly visible in
Lemma~\ref{lem:place}. The two supporting lines locate a path that
separates the ends because the sides of the cone restrict how an
axial crossing can pass it. In a full annulus a crossing could go
around either end of this path. The argument therefore leaves open
the corresponding estimate for unrestricted annular crossings.
The exponent obtained here also depends on the opening angle through
both the finite set of placements and the ratio of successive scales.

\paragraph{Provenance.}
An earlier project note attributes the estimate in
Theorem~\ref{thm:main} to the first assertion of Theorem~2 of an
internal manuscript dated December~27, 2026. It attributes the
averaged products and recentering to Appendix~B, Sections~1--2 and~4,
of that manuscript, and the crossing scores, supporting directions
and square averages to Sections~2--5 of a preliminary cone proof.
The external publication status of the internal manuscript remains
unverified. The present account is self-contained and makes no
independent claim of novelty or priority.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}